\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,xcolor}
\usepackage[colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,urlcolor=blue!45!black]{hyperref}
\newtheorem{theorem}{Theorem}

\newcommand{\E}{\mathbb E}\newcommand{\PP}{\mathbb P}
\newcommand{\ind}{\mathbf 1}\newcommand{\Pois}{\operatorname{Pois}}

\title{Good--Turing Risk and Calibrated Discovery\protect\\for Overlapping Batches}
\author{Christopher D. Long}
\date{2 December 2026\\Research draft, version 0.1}
\hypersetup{allcolors=blue!50!black}
\hypersetup{pdfauthor={Christopher D. Long},pdftitle={Good--Turing Risk and Calibrated Discovery for Overlapping Batches}}
\begin{document}
\maketitle
\begin{abstract}
Suppose each survey records a random set of features. The expected number of
unseen features in the next set and the probability of any discovery depend on
different aspects of the population. For the first target we derive an exact
Good--Turing risk kernel and a nonnegative unbiased estimate of its Poisson
risk from coincident singleton and doubleton observation histories. At fixed
batch probabilities and sizes, disjoint feature blocks maximize that risk.
For a known batch-size cap $B$, correcting for the random survey count improves
the sharp uniform Poisson risk constant from $1$ to $0.608037$ in units of
$B^2/t$. The same asymptotic constant governs the worst fixed-sample risk of
the ordinary incidence estimator. We construct a two-sided fixed-sample
confidence interval from marginal counts by combining a read-$B$ moment bound
with whole-batch deletion. For the probability of any discovery we give an
incidence-based holdout bound requiring no size cap. We also characterize the
attainable law of the next discovery count from panel marginals and derive a
simultaneous prediction rule for future discovery paths. The confidence and
prediction statements specify which observations their coverage averages over.
\end{abstract}

\section{Observations, targets and information}
A batch $C$ is a finite subset of a countable label space, with law $q$,
and successive batches are iid. The empty batch is a valid observation.
Write $p_i=\PP(i\in C)$, $p_{ij}=\PP(i,j\in C)$, including $p_{ii}=p_i$.
Assume $\sum_i p_i=\E|C|<\infty$ for incidence means. A bound $|C|\le B$,
when invoked, uses a positive integer and holds for the population. Let $D$ be the record, $S$ its
observed union, $X_i$ the occurrence count and $F_r=\sum_i\ind\{X_i=r\}$.
In the fixed design the record has $n$ batches. In the Poisson design its
length $N\sim\Pois(t)$ is independent of the iid sequence and $t>0$ is known.
In either experiment the realized unseen incidence mass and hit probability are
\[
 U=\E[|C'\setminus S|\mid D]=\sum_{i\notin S}p_i,\qquad
 P=\PP(C'\not\subseteq S\mid D)
\]
for an independent next batch $C'$. Thus $U$ can exceed one. Missing
batch-type mass is instead $\sum_{A:M_A=0}q_A$, where $M_A$ counts whole
batches of type $A$. A previously unseen combination of familiar labels
changes batch-type mass without revealing a feature. Distinct future
discoveries count each new label only once across a specified future window.
Recaptures count labels already in $S$. Richness counts positive-incidence
labels, while $\#\{i:X_i\le r,\ p_i>0\}$ counts insufficiently covered labels.
These counts can be infinite even when $U$ is finite.

The rate-weighted measure $\sum_i p_i\delta_{p_i}$ suffices for additive
first moments. For instance its $(k-1)$st moment $\sum_i p_i^k$ is recovered
without bias by $\sum_i\binom{X_i}{k}/\binom{n}{k}$ for $1\le k\le n$.
Normalized incidence diversity uses the probabilities $p_i/\sum_j p_j$
when the denominator is positive. The normalization and Hill transformation
are nonlinear. A complete law $q$ determines $p_i$ and simultaneous
incidences of all orders. Marginals alone need not identify even $P$ for a
specified $S$. Take two labels and compare $q_{12}=1/4$ with
$q_1=q_2=1/4$, assigning remaining mass to the empty batch in each case.
With $S$ empty both give $U=1/2$, but $P=1/4$ and $1/2$ respectively.
Selecting a uniform slot from a batch padded to two slots gives the
same one-label observation law in both models. Whole batches distinguish them.

Finite data impose an additional limit even if the full iid experiment
identifies $q$. Give the empty batch mass $1-\epsilon$ and distribute
$\epsilon$ over $L$ fresh singletons. Relative to an always-empty population,
the total variation distance of $n$-record laws is $1-(1-\epsilon)^n$ for
every $L$. An honest finite deterministic upper richness endpoint at the
all-empty record is impossible over this class. If the target counts objects
of zero detection probability as well, arbitrary additions preserve the
entire observation law. An actual population under heterogeneous
capture requires a sampling design or explicit assumptions about inclusion.
Independent object histories and fixed-size marking have separate
likelihoods in the capture--recapture companion \cite{repository}.

\section{The sampling kernel and first-moment inversion}
Condition the independent type clocks of rates $q_A$ on all terminal counts
(times are measured in units of effort). Each indexed occurrence then has
an independent uniform time as a fraction of the total horizon. With interval
lengths $v_j$ summing to one, the conditional increment PGF is
\[
 \prod_A\left(\sum_j v_j\prod_{i\in A}z_{ij}\right)^{M_A}.
\]
For a two-interval split this is the scalar bridge. Shared events give
conditional raw count covariance
$(\min(u,v)-uv)\sum_{A\ni i,j}M_A$ at times $u,v$.
The rate parameters have disappeared from the conditional experiment.
At fixed retained size $k$, the type vector $b$ has probability
$\prod_A\binom{M_A}{b_A}/\binom nk$ for $\sum b_A=k$. Thus the retained
PGF is $[y^k]\prod_A(1+y\prod_{i\in A}z_i)^{M_A}/\binom nk$.
Both statements follow by assigning one mark per indexed event or choosing
its index in a uniform subset. The handoff's records $(12,3)$ and $(13,2)$
have identical marginals but different retained PGFs. Auxiliary times permit
exact averaging of statistics on nested surveys. Given the entire terminal
record, averaging independent auxiliary randomness cannot increase squared
error for a target determined by that record and the model (conditional Jensen).

Write $K_{n,k}g$ for the average over subsets of a symmetric statistic.
Every fixed indexed subset is iid. Hence $\E K_{n,k}g=\E_{q,k}g$.
In particular if $g_k\ge0$ and $\sum_k\pi_t(k)\E_{q,k}g_k\le1$, then
$\E\sum_{k\le n}\pi_t(k)K_{n,k}g_k\le1$, with
$\pi_t(k)=e^{-t}t^k/k!$. The missing tail stays outside the sum. The
inequality can be strict even with equality in the original experiment.
Conditional on the endpoint, the bridge history supplies no further rate information.
These bridge and transfer principles predate this work \cite{last,repository}.

For one label, $X_i\sim\mathrm{Bin}(n,p_i)$ or $\Pois(tp_i)$.
Thus $\E F_1/n=\E U_{n-1}$, with bias $\sum_i p_i^2(1-p_i)^{n-1}$
for $U_n$; $\E F_1/t=\E U$ in the Poisson design. More generally,
$(r+1)\E F_{r+1}(n+1)/(n+1)=\sum_i p_i\PP(X_i(n)=r)$.
Expected future discoveries observed at least $r$ times in $m$ new iid
batches equal $\sum_i(1-p_i)^n\PP(\mathrm{Bin}(m,p_i)\ge r)$.
Replacing the absence factor by $1-(1-p_i)^n$ gives recaptures with the
same threshold. Applying the same formulas to the type labels $A$ recovers
batch-type quantities. For a finite population Cauchy--Schwarz on the
binomial probabilities yields
$2n\E F_0\E F_2\ge(n-1)(\E F_1)^2$ for $n\ge2$, with the familiar
Poisson factor $2\E F_0\E F_2\ge(\E F_1)^2$. These are population moment
inequalities behind Chao2; a sample ratio needs separate calibration.
The rarefaction mean $\sum_{X_i>0}[1-\binom{n-X_i}k/\binom nk]$
likewise uses only marginal counts \cite{colwell,ayed}.

For independent Poisson past and future efforts $t,s$ in the same law,
write $b=s/t$. The sum over labels of the following statistic of $X_i$
has the same mean as the number of new features with future frequency at least $r$:
\[
 g_{r,b}(j)=\ind\{j\ge r\}(-1)^{j-r}\binom{j-1}{r-1} b^j
 \quad (r\ge1,\ g_{r,b}(j)=0\text{ for }j<r).
\]
Indeed for $a=tp_i$, expand
$1-e^{-ba}\sum_{l<r}(ba)^l/l!$ in powers $a^j/j!$, using
$\sum_{l=0}^{r-1}(-1)^l\binom jl=(-1)^{r-1}\binom{j-1}{r-1}$ for $j\ge r$.
Multiplication by $e^{-a}$ accounts for past absence. For finitely many
independent survey designs with rates $p_{id}$ and paired past/future
efforts $t_d>0,s_d\ge0$ and $\sum_i p_{id}<\infty$, multiply the corresponding $g$'s \emph{per label}
and sum. This recovers the mean count absent from every past survey and
passing every future threshold. Matching feature labels across surveys is
necessary. For fixed finite efforts each absolute Poisson series is bounded
by a constant times $p_{id}$ on $[0,1]$, so the sums are justified. Instability
may nevertheless grow rapidly with the horizon. For fixed $n$ there is no
general exact extrapolator even for one possible feature: expectations of
statistics are polynomials of degree at most $n$, whereas
$(1-p)^n[1-(1-p)^m]$ has degree $n+m$ for $m>0$ \cite{good,eriksson}.

\section{Exact risk and the extremal geometry of overlap}
Let $c=p_{ij}$, $p=p_i$, $s=p_j$ and $u=p+s-c$ for an ordered pair.
Write $R_P(t)=\E(F_1/t-U)^2$ and $S(t)=\sum_i p_i e^{-tp_i}$.
In the next two risk identities it suffices that $\E|C|^2<\infty$.
For each label let $H_i$ be its set of observed batch indices, and let
$n_H$ count labels with the same nonempty $H_i=H$.

\begin{theorem}[Pair risk and a history estimator]\label{thm:risk}
In the Poisson design,
\[
 R_P(t)=\sum_{i,j}(c/t+c^2)e^{-tu},\qquad
 \widehat R_P=t^{-2}\Big(\sum_{|H|=1}n_H^2+2\sum_{|H|=2}n_H^2\Big)
 \quad\text{satisfies}\quad \E\widehat R_P=R_P(t).
\]
For prescribed positive type probabilities and sizes, replacing each type's
features by private copies maximizes $R_P(t)$ on an unrestricted label space.
Equality in the resulting bound holds precisely when distinct positive types
have disjoint label sets.
\end{theorem}
\begin{proof}
Set $a=tp$, $b=ts$, $z=tc$, $v=tu$ and $Y_i=\ind_{X_i=1}-a\ind_{X_i=0}$.
Shared, $i$-only and $j$-only event counts are independent Poissons. The
probabilities of $(0,0),(1,0),(0,1),(1,1)$, multiplied by $e^v$, are
$1,a-z,b-z,(a-z)(b-z)+z$. Therefore $\E Y_iY_j=(z+z^2)e^{-v}$, also on
the diagonal. Equal indexed histories of size $k$ have probability
$e^{-v}z^k/k!$. Summing for $k=1,2$ proves the estimator claim. Finite
label truncations converge in squared mean since $F_1$ is dominated by the
compound Poisson total incidence and $U\le\E|C|$.

Put $x_A=tq_A$ and $f(x)=(1+x)e^{-x}$. Expand the factor $z$ as a sum of
$x_A$ over types containing the pair. For each summand $v\ge z\ge x_A$,
so $(1+z)e^{-v}\le f(x_A)$ by monotonicity. This gives
$t^2R_P\le\sum_A |A|^2x_A f(x_A)$. Private copies attain equality.
Any label shared by two positive types gives strict inequality in its
diagonal term because $f$ is strictly decreasing on $(0,\infty)$.
\end{proof}

For at most $K$ positive types and $|C|\le B$, with at least $BK$ available
labels, the exact maximum is $B^2$ times the ordinary $K$-label maximum
under the same Poisson effort. The uniform and one-heavy phase classification
in \cite{phase} thus transfers with a \emph{type} budget; a feature budget
can forbid the private-block extremizers. With unrestricted type count the
supremum is $B^2/t$, approached by increasingly many equiprobable private
full blocks. The statistic $\widehat R_P$ uses expected $O(N+L)$ hashing operations
for $L$ observed incidences: retain the first two indices and a saturation
flag for each feature. Unbiased risk estimation alone gives no studentized
coverage guarantee.

\begin{theorem}[Removing survey-count noise]\label{thm:control}
Suppose $|C|\le B$. For a fixed real $h$, let
$T_h=(F_1-h B(N-t))/t$. Its mean error for $U$ is zero and
\[
 R_h=R_P(t)+(h^2B^2-2hB S(t))/t.
\]
For $h\ge0$, $tR_h/B^2\le h^2+e^{-2h}$. Let $h_*=e^{-2h_*}>0$ and
$\kappa=h_*^2+h_*=0.6080367865\ldots$. The bound $R_{h_*}\le\kappa B^2/t$
is attained at $t=2h_*K$ for each positive integer $K$. The constant is
optimal asymptotically in the class of all deterministic linear coefficients
$h_t$, with unrestricted type count.
\end{theorem}
\begin{proof}
$N-X_i$ is independent of $X_i$, so $\E[Y_i(N-t)]=tp_i e^{-tp_i}$.
This gives the risk identity. Since $z\le a\le v$ and
$\sum_j p_{ij}=\E[|C|\ind_{i\in C}]\le B p_i$, the pair formula yields
$tR_P\le B\sum_i p_i(1+tp_i)e^{-tp_i}$. Subtract the covariance term
and maximize $(1+x-2h)e^{-x}$ over $x\ge0$ to obtain $e^{-2h}$.
Use $\sum_i p_i\le B$ and minimize $h^2+e^{-2h}$. On $K$ equiprobable
private full blocks, with $x=t/K$, the normalized risk is exactly
$(h-e^{-x})^2+(1+x)e^{-x}-e^{-2x}$. Take $x=2h_*$ or take the nearest
positive integer $K$ to $t/(2h_*)$ as $t\to\infty$. Dropping the square
proves the lower bound for any sequence $h_t$.
\end{proof}

Projecting $T_{h_*}$ onto $[0,B]$ and taking radius
$B\sqrt{\kappa/(\alpha t)}$ gives a Poisson-design interval by Markov's
inequality. $N$ includes empty batches. With $t=10$, $B=2$, the exact
model MSEs (rounded) illustrate the distinction between worst-case and
pointwise performance.
\begin{center}
\begin{tabular}{lrr}\toprule
Equiprobable batch types & $F_1/t$ & $T_{h_*}$\\\midrule
Twelve disjoint pairs & .31870535 & .24318264\\
Twelve edges of a cycle & .13083149 & .13911055\\
A single fixed pair & .00019976 & .07287789\\\bottomrule
\end{tabular}
\end{center}

\begin{theorem}[Fixed-size canonical risk]\label{thm:fixed}
Write $R_F(n)=\E(F_1/n-U_n)^2$. For $n\ge2$ the exact summand per ordered
pair is
\[
 (1-u)^{n-2}\left[(c-pu)(c-su)+(c-ps)/n\right].
\]
Uniformly in $n\ge1$ and $|C|\le B$,
$|R_F(n)-R_P(n)+S(n)^2/n|\le23B^2/n^2$. Consequently
$R_F(n)\le (\kappa+23/n)B^2/n$ and its supremum is
$\kappa B^2/n+O(B^2/n^2)$. The supremum ranges over unrestricted label
and type counts.
\end{theorem}
\begin{proof}
Write $b=(1-u)^{n-2}$. Enumerate the same four joint count events as in
Theorem~\ref{thm:risk}. Their probabilities are $(1-u)^n$,
$n(p-c)(1-u)^{n-1}$, $n(s-c)(1-u)^{n-1}$, and
$nc(1-u)^{n-1}+n(n-1)(p-c)(s-c)b$. Expansion gives the stated summand,
with $0^0=1$. For $n\ge4$ put $x=nu$, $e_u=e^{-x}$. Telescoping the
difference between $(e^{-u})^n$ and $(1-u)^n$, using
$0\le e^{-u}-(1-u)\le u^2/2$, gives
$|b-e_u|\le(2x+x^2/2)e^{-x/2}/n$ and $b\le e^{-x/2}$.
The pair contribution to the remainder is the sum
\begin{align*}
 &(b-e_u)(c^2+c/n)-bcu(p+s)+bpsu^2\\
 &\hspace{18mm}{}-ps(b-e_u)/n-ps e_u(1-e^{-nc})/n .
\end{align*}
Use $p,s,c\le u$, $1-e^{-nc}\le nc$,
$\sum c,\sum ps\le B^2$ and $A_k=(2k/e)^k=\sup_{x\ge0}x^ke^{-x/2}$.
The five absolute sums, in units $B^2/n^2$, are bounded respectively by
$A_3/2+5A_2/2+2A_1$, $2A_2$, $A_2$, $2A_1+A_2/2$, $4/e^2$.
For example, in the last use $ps\le u^2$ after factoring out $c$.
Their sum is below 23. For $n\le3$ use $R_F\le B^2$, $R_P\le B^2/n$,
$S\le B$. Completing a square gives
$R_P(n)-S(n)^2/n\le R_{h_*}(n)$. On the private uniform blocks the leading
normalized expression is $(1+x)e^{-x}-e^{-2x}$. Taking
$K$ nearest to $n/(2h_*)$ gives the asserted matching order.
\end{proof}

The fixed-size all-estimator minimax risk is at least $B^2$ times that of
ordinary missing mass: encode each label as a known private $B$-block.
The observed experiments are equivalent and the target scales by $B$.
This gives the minimax rate with Theorem~\ref{thm:fixed}; determining the
all-estimator constant remains open. The ordinary fixed-size constant
$\kappa$ is known \cite{acharya,skorski}. Unbiased estimation of $R_F(n)$ for
all laws needs two additional batches already on one possible feature:
the risk $p^2(1-p)^n+(p/n)(1-p)^{n-1}$ has degree $n+2$. Two suffice:
for each training $n$-subset of $n+2$ observations, multiply
$(F_1/n-Z_1)(F_1/n-Z_2)$, where each $Z_j$ is the number new relative to
that same training subset in validation batch $j$. Average over subsets.
Conditional independence gives the required expectation.

\section{Finite-sample confidence from marginal counts}
A species-wise product of ordinary marginal moment generating functions can
underestimate the true normalizer. Two features always observed together give
$\E Z^2>(\E Z)^2$ for a nonconstant factor $Z$. A replacement is the
generalized H\"older inequality of Finner \cite{finner}. If nonnegative
functions $G_i$ depend on the independent type counts incident to $i$, and
$w_i>0$ satisfy $\sum_{i\in A} w_i\le1$ for every positive type, then
\[
 \E\prod_i G_i^{w_i}\le\prod_i (\E G_i)^{w_i}.
\]
For finite families integrate one independent coordinate at a time, applying
H\"older to its incident functions with weights $w_i$ and filling unused
weight with the constant one. For countably many input coordinates and a finite panel, approximate
each factor in its indicated norm by conditional expectations on increasing
finite coordinate sets and use Fatou. For factors of feature counts one
can also aggregate clocks by their intersection with the panel. Take growing panels and Fatou for nonnegative products with an
almost sure limit. With unknown hypergraph and a known cap take $w_i=1/B$.
An observed batch maximum cannot establish this population constraint.

\begin{theorem}[A marginal-count interval for realized unseen incidence]\label{thm:ci}
Fix $n\ge1$, $B\ge1$, $0<\alpha<1$, $0<t\le n$ and $0<h\le1/2$ before
seeing the data. Let $K\sim\Pois(t)$ conditioned on $K\le n$, and conditional
on $K$ retain a uniform $K$-subset of the record. Define
\[
 \rho=\PP(\Pois(t)\le n),\quad d=1-\E K/n,\quad
 A=\E_{\rm del} F_1^{[K]},\quad
 L=\log(2/(\alpha\rho)).
\]
Set $r_+=B(h/2+L/(ht))$, $r_-=B(3h/5+L/(ht))$. The interval with endpoints
\[
 \max\left(0,\frac{A/t-r_--dB}{1-d}\right),
 \qquad \min(B,A/t+r_+)
\]
covers $U_n$ with probability at least $1-\alpha$ for every such iid
population. Only the positive marginal counts and the total sample size
enter the procedure.
\end{theorem}
\begin{proof}
For $X\sim\Pois(a)$ put $Y=a\ind_{X=0}-\ind_{X=1}$. Its mean is zero.
Let $m_l(a)=\E e^{lY}$. Using the probabilities at zero and one,
\[
 \frac{m_l(a)-1}{a}
 =\int_0^l\left(e^{-(1-v)a}-e^{-a-v}\right)\,dv .
\]
For $0\le v\le1/2$ the integrand at $a=0$ is $1-e^{-v}\le v$, and it
vanishes as $a\to\infty$. At an interior maximum the derivative is zero
and the value is $v e^{-(1-v)a}\le v$. For $l=-h$ write the integrand
after reversing sign as $e^{v-a}-e^{-(1+v)a}$, $0\le v\le h$. It is
decreasing in $a$ since $1+v\le e^v$. Therefore
\[
 \log m_h(a)\le ah^2/2,\qquad
 \log m_{-h}(a)\le a(e^h-1-h)\le 3ah^2/5 .
\]
For the last inequality bound the series divided by $h^2$ by
$1/2+(h/6)/(1-h/4)\le25/42$. Since $\sum_i tp_i\le tB$, Finner with
$w_i=1/B$ proves that $\exp\{l(tU-F_1)/B-c_l\}$, with
$c_h=th^2/2$, $c_{-h}=3th^2/5$, has expectation at most one in the
Poisson experiment. The exponent converges on countable supports:
$U\le B$ and $F_1\le BN$.

Transfer the score at the candidate true $q$ by the unnormalized deletion
weights. The transferred score dominates, by Jensen,
\[
 \rho\exp\{l(t\E_{\rm del}U_{[K]}-A)/B-c_l\}.
\]
Any feature already seen in the full record has a specified occurrence.
Losing it requires deleting that occurrence, of probability $d$. Thus
$U_n\le\E_{\rm del}U_{[K]}\le(1-d)U_n+dB$.
Use the lower bound at $l=h$, the upper at $l=-h$, and apply Markov to
each dominated score at threshold $2/\alpha$. Solving the two inequalities
gives the displayed interval. In particular the factor $\rho$ survives the
conditional averaging.
\end{proof}

A feature of frequency $x$ contributes the mean of
$x\binom{n-x}{K-1}/\binom nK$ to $A$ (zero for $K=0$).
The implementation computes all contributions in $O(n+D)$ rational
operations for $D$ observed features. Let $a_x$ be the deletion probability
of avoiding $x$ marked events. Then $a_0=1$, $a_1=d$ and the contribution
is $x(a_{x-1}-a_x)$. To see the recurrence set
$G(s)=\sum_{k=0}^n t^k s^{n-k}/k!$. Its coefficient of $(s-1)^x$ is
$G(1)\binom nx a_x$. Expand
$s^2G'=(ns-t)G+t^{n+1}/n!$ at one to obtain
$(n-x)a_{x+1}=(n-t-2x)a_x+xa_{x-1}$ for $1\le x<n$.
Cantelli gives $\rho\ge (n+1-t)^2/[(n+1-t)^2+t]$.
The code rounds the logarithmic penalty upward using rational arithmetic.
These are arithmetic-operation bounds; rational bit lengths grow with $n$.

For $n\ge2$ choose $t=n-\lfloor\sqrt n\rfloor$. Then $\rho\ge1/2$,
$d\le(n-t+\sqrt t/\rho)/n\le3/\sqrt n$ by Cauchy--Schwarz.
Taking $h$ of order $\min(1/2,\sqrt{\log(4/\alpha)/t})$ gives
width $O(B\sqrt{\log(4/\alpha)/n})$ for $\log(4/\alpha)=O(n)$
(after intersection with the parameter range).
This width order is necessary at fixed conventional confidence. Give each
of $2n$ disjoint $B$-blocks probability $p/(2n)$ and give the empty batch
the remainder. On a record with $D'$ distinct blocks the target is
$Bp(1-D'/(2n))$. At $p_0=1/2$, $p_1=1/2+1/(4\sqrt n)$ the record KL
divergence is $-(n/2)\log(1-1/(4n))\le1/6$. By Pinsker the total
variation distance is at most $1/\sqrt{12}$. Under the first law any honest
interval covers both record-dependent targets with probability at least
$1-2\alpha-1/\sqrt{12}$. Their separation is at least $B/(8\sqrt n)$.

There is a joint version for several insufficient-coverage masses
$U_r=\sum_i p_i\ind_{X_i\le r}$. Replace $Y$ by
$Y_r=a\ind_{X\le r}-X\ind_{X\le r+1}$, which is centered by Poisson shifting.
For a fixed finite direction $l$ use the deterministic normalizer
$t\sup_{0<a\le t}a^{-1}\log\E\exp(\sum_r l_rY_r)$.
The ratio stays bounded at zero by Taylor expansion, and the log moment
is nonnegative by Jensen. The same Finner argument proves calibration.
For $r<n$ the loss term enlarging $U_r$ after deletion is bounded in
conditional mean by $d_r(B-U_r)$, with
$d_r=1-\E[(K)_{r+1}]/(n)_{r+1}$, where $(x)_j$ is the falling factorial.
A previously well-covered label has $r+1$ specified incidences; keeping
them all precludes loss of coverage. At $r\ge n$ loss is zero. Use the
appropriate sign per coordinate and univariate hypergeometric means for
the observable scores. A preset mixture of the resulting e-values tested
at $1/\alpha$ gives a joint region by one Markov inequality. Optimizing
a direction on the same data needs a new justification.

\section{Probability of a new feature and a joint sequential bound}
\begin{theorem}[Holdout inversion]\label{thm:hit}
Fix a validation size $1\le h\le n$ and $0\le a<1$. For each $h$-subset
$J$ let $L_J$ count validation batches which contain a feature absent from
the union of the training complement. Set
$V_h(a)=\binom nh^{-1}\sum_J a^{L_J}$, with $0^0=1$. A distribution-free
upper confidence limit for the full-record probability $P_n$ is
\[
 \min\left(1,\frac{1-(\alpha V_h(a))^{1/h}}{1-a}\right).
\]
It requires the complete incidence record and no bound on batch size.
\end{theorem}
\begin{proof}
Conditional on a given training complement, $L_J$ is binomial with size $h$
and hit probability $P_{-J}$. Its PGF at $a$ is
$[1-(1-a)P_{-J}]^h$. Since $P_n\le P_{-J}$, replacing the training target
in the denominator by $P_n$ decreases the normalized score. In the only
singular case ($a=0$ and hit probability one), define the zero score on the
almost sure event $L_J>0$. The score with the training target has expectation
at most one. Averaging over $J$, applying Markov, and including equality at
the endpoint gives the claim. When $V_h(0)=0$ the limit is one.
\end{proof}

At $a=0$, $V_h(0)$ is the fraction of deletions that preserve the full union.
The excluded events are $H_i\subseteq J$ for observed histories of size
at most $h$. Inclusion--exclusion groups signed coefficients by union $H$,
with a term $\binom{n-|H|}{h-|H|}/\binom nh$ for each such union. Duplicate
histories give one exclusion. Singleton histories force their incident
batch to stay in training. On each connected component of the remaining
histories the algorithm forms the polynomial counting permissible deletions
by size, then convolves the polynomials up to degree $h$. With $d_j$ distinct
histories in component $j$, the counting work after component formation is
$O(\sum_j [(d_j+h)2^{d_j}+h^2]+h+1)$ arithmetic/mask operations.
Masks have $n$ bits. Direct enumeration for general $a$ takes
$O((L+n+1)\binom nh)$ expected hash operations. Exact computation for varying
$h$ is \#P-hard under Turing reductions even at $B=3$. Take one batch per
vertex of a cubic graph and one feature per edge, observed at both ends.
Union-preserving deletions are independent sets, and summing their counts
over all $h$ counts all independent sets \cite{greenhill}. Alternatively
average the numerators over $R$ independent uniform splits chosen independently
of the record. This is already a valid randomized score for any fixed $R$,
by the same training-complement proof; its conditional Monte Carlo variance
is at most $1/(4R)$. The
normalized scores $V_h(a)/[1-(1-a)P_n]^h$ can be mixed with fixed weights. At $h=1$
the complementary coverage fraction counts batches bearing at least one
singleton label. Dividing that count by $n$ estimates $\E P_{n-1}$ without
bias, by exchangeability. On a record consisting of one repeated nonempty
batch, any $h<n$ gives $V_h(0)=1$ and limit $1-\alpha^{1/h}$.

A sequential variant covers the hit probability and unseen incidence jointly.
Let $S_j$ denote the union through batch $j$ and condition on the chronological
history $\mathcal F_j$. Take $Z_j=\ind\{C_j\not\subseteq S_{j-1}\}$ for hits
or $Z_j=|C_j\setminus S_{j-1}|/B$ for incidence. In either case
$x_{j-1}=\E[Z_j\mid\mathcal F_{j-1}]$ is nonincreasing along every path.
For predictable $0\le\gamma_j<1$ put
\[
 E_n(x)=\prod_{j=1}^n\frac{1-\gamma_j Z_j}{1-\gamma_j x}.
\]
$E_n(x_n)$ is a nonnegative supermartingale at the true law: it is at most
$E_n(x_{n-1})$, whose conditional expectation is $E_{n-1}(x_{n-1})$.
Ville's inequality applied to a fixed convex mixture of the two true
processes gives simultaneous, all-time coverage of the pairs
$(P_n,U_n/B)$ by inversion at $1/\alpha$. Predictable stakes and stopping
based on the observed past are allowed. The argument uses the same iid
next-batch law throughout. Changing survey fields adaptively can change the
conditional means in either direction. This extends classical bounded-mean
betting \cite{betting} to these decreasing targets.

The same sequential proof applies to fixed blocks of $m$ batches at block
boundaries. Use $Z$ equal to the number of newly discovered features reaching
a prespecified threshold $r\le m$, divided by $\lfloor mB/r\rfloor$. Its
conditional expectation is a sum of fixed binomial tails over a shrinking
set of unseen labels.

\section{Sharp recovery from known incidence marginals}
Fix a finite panel $I$ of $d$ labels, such as specified labels outside a
given observed union. Suppose their true marginal probabilities are supplied,
and outside labels impose no further constraints. Write
$p_{(1)}\ge\cdots\ge p_{(d)}$ for their rearrangement.
\begin{theorem}[Feasible discovery count laws]\label{thm:geometry}
A probability vector $(g_s)_{s=0}^{\min(B,d)}$ is the law of $|C\cap I|$
for some population with the supplied marginals and $|C|\le B$ if and only if
\[
 \sum_i p_i=\sum_s s g_s,\qquad
 \sum_{i=1}^k p_{(i)}\le\sum_s \min(k,s)g_s\quad(1\le k\le d).
\]
For rational marginals and masses with common denominator $m$, the same
conditions permit an actual table of $m$ equally likely indexed batches.
For $B\ge1$ and compatible marginals ($\sum_i p_i\le B$), the sharp continuous interval for the hit probability is
\[
 \left[\max\left(\max_{i\in I}p_i,\frac{\sum_{i\in I}p_i}{B}\right),
                  \ \min\left(1,\sum_{i\in I}p_i\right)\right]
\]
(with the empty-panel maximum zero).
\end{theorem}
\begin{proof}
Send $p_i$ units of flow from the source to feature $i$, at most $g_s$ from
each feature to a size-$s$ node, and at most $s g_s$ from there to the sink.
For a source-side feature subset $J$, minimizing the cut over size nodes
costs $\sum_{i\notin J}p_i+\sum_s\min(|J|,s)g_s$. At each cardinality the
largest demand comes from the largest marginals. The cut theorem gives
saturation exactly under the displayed constraints. For $g_s>0$, divide
the resulting flows to size $s$ by $g_s$. The vector lies in
$[0,1]^d\cap\{\sum x_i=s\}$, whose vertices are binary: two fractional
entries can be perturbed oppositely and one fractional entry contradicts
integrality of $s$. Mix the binary vertices within that stratum. On a
common denominator grid instead make $m g_s$ separate row nodes of size
$s$, with unit feature-to-row capacities and source capacities $m p_i$.
The same cuts scale by $m$, and integral maximum flow produces the table.
This is the degree-sequence construction of Gale and Ryser \cite{ryser}.

For positive hit probability $v$, the conditional marginals $p_i/v$ on a
nonempty batch lie in $[0,1]^d$ with sum in $[1,B]$. Conversely every such
vector is a mixture of nonempty binary vectors of size at most $B$: if the
sum is interior, one can perturb a fractional entry, and on either integer
boundary the previous vertex argument applies. Mixing with an empty batch
gives exactly $v$. The all-zero case is immediate.
\end{proof}

A prescribed grid requires rounding the hit count: on $m$ equiprobable rows,
each integer $H$ from $\max(\max_i mp_i,\lceil\sum_i mp_i/B\rceil)$ to
$\min(m,\sum_i mp_i)$ is attainable when all $mp_i$ are integral. For $H>0$,
fill $H$ rows cyclically using $mp_i$ successive slots for each feature;
no label repeats in one row, all rows are nonempty, and their sizes differ
by at most one. A tail probability or convex loss of the novelty count has
sharp extrema by linear programming in $g$, and any violated cut is a
certificate of infeasibility. Sorting the rates and accumulating successive
size tails checks the cuts in $O(d\log(d+1)+B)$ arithmetic operations.
If marginal intervals are simultaneous, projecting the same size strata
with variable flow and interval source demands gives a conservative
confidence region by set inclusion. A region for structural marginals
requires a separate sampling argument. If seen-label marginals, forbidden
batch types, or matching constraints are supplied, use nonnegative variables
$q_A$ on the permitted types with their exact linear constraints. The
unrestricted-panel extrema may enlarge that feasible set.

\section{Prediction of a realized future survey}
Let the future consist of $m$ independent batches and let $Y_r$ count features
absent from the past and appearing at least $r$ times in the future.
For retained subsets of past and future with retained novelty $Y_r'$,
$d_I$ observed past labels lost, and $\ell$ retained future batches, one has
\[
 Y_r'-\min(d_I,\lfloor B\ell/r\rfloor)
 \ \le Y_r\le\ Y_r'+\min(B(m-\ell),\lfloor Bm/r\rfloor).
\]
On the left, extra discoveries require lost historical labels and $r$
retained incidences each. On the right, losing a truly new qualifying label
requires at least one removed future incidence. At $r=1$ the bounded-weight
sandwich already appears in the transfer companion \cite{repository}.

Here is a separate rank construction, using the complete future path as
a single prediction target. After an optional pilot, group observations
into $b$ past blocks of length $m$ and one future block of length $m$.
Conditional on the pilot, assume exchangeability of these ordered blocks.
For each block $j$ of the augmented record form the vector $Z_j(h,r)$
of features absent from the pilot and all other blocks and observed at least
$r$ times through row $h$ of block $j$, $1\le r\le h\le m$.
Write $j=0$ for the future. For a fixed real score $a$ (possibly chosen
on the pilot), the conservative rank of $a(Z_0)$ is
$(1+\#\{j\ge1:a(Z_j)\ge a(Z_0)\})/(b+1)$. Given the unordered multiset
of complete blocks and the pilot, the designated future block has a uniform
index. This rank is a valid p-value by exchangeability \cite{conformal}.
It would require knowing the future; the following projection uses only the past.

\begin{theorem}[Projection over future completions]\label{thm:rank}
Assume $|C|\le B$, allow arbitrary fresh labels and empty batches. In each
historical block $j$ identify its labels $P_j$ absent from the pilot and
other past blocks. Let $v_{jf}$ be the prefix/threshold indicator vector of
label $f\in P_j$, and $W_j=\sum_{f\in P_j}v_{jf}$. For a feasible future
path $y$ set $K=mB-\sum_{r=1}^m y(m,r)$ and
\[
 c_j=\min\{|D|:D\subseteq P_j,\quad
 a(W_j-\textstyle\sum_{f\in D}v_{jf})\ge a(y)\}.
\]
An impossible comparison costs infinity. In increasing order of costs, set
\[
 p^*(y)=\frac{1+\max\{k:\sum_{j=1}^k c_{(j)}\le K,\ 0\le k\le b\}}{b+1}.
\]
This is the largest attainable complete-data rank at that path. The
feasible $y$ with $p^*(y)>\alpha$ form a joint prediction set of coverage
at least $1-\alpha$, also for any smaller permitted family of batches.
\end{theorem}
\begin{proof}
Pad absent coordinates by zero and put $u_{hr}=y(h,r)-y(h-1,r)$.
Feasibility is exactly integer $u_{hr}\ge0$, $\sum_r u_{hr}\le B$ and
$u_{hr}\le y(h-1,r-1)-y(h-1,r)$ for $r\ge2$. Introduce $u_{h1}$ new labels
and advance $u_{hr}$ labels of previous frequency $r-1$ in distinct groups.
This realizes the path using $\sum_r y(m,r)$ slots. Each private historical
label hit by the future loses its \emph{whole} signature $v_{jf}$.
The $P_j$ are disjoint, so any choice of up to $K$ private labels can be
hit by filling free slots once per selected label. Thus turning $k$
comparisons true costs at least the sum of the $k$ smallest costs and the
best feasible $k$ is attainable. The projected p-value dominates the rank
of the realized completion. The assertion follows from its conditional rank
law. It averages over historical and future blocks; the given historical
record does not have a conditional coverage guarantee.
\end{proof}

For one scalar $y=Z_0(m,r)$, choose $K=mB-ry$; place exactly $r$ copies
of each of $y$ fresh labels in cyclic row positions to attain this
budget. $W_j$ then counts private labels occurring at least $r$ times.
For the upper-tail score $a(x)=x$, $p^*(y)=(1+\#\{j:W_j\ge y\})/(b+1)$;
this upper prediction rule also works without a cap. For $a(x)=-x$ the
cost is $(W_j-y)_+$. When $b+1<1/\alpha$, every feasible candidate passes.
A general vector score can be expensive: for $d'$ queried coordinates,
a block with $s$ private features has at most $(s+1)^{d'}$ possible
sums of their signatures. A 0/1 subset recursion keeping the least cost
for each sum uses $O(d'(s+1)^{d'+1})$ arithmetic operations for a given
block, apart from evaluation of $a$. This bound concerns score evaluation
on a specified set of coordinates; the full path determines the free slots.
No optimal-width assertion is implicit in an exact rank projection.

\section{Scope and prior results}
Good and Good--Toulmin supply the classical singleton and extrapolation
lineage \cite{good}. Sample-based rarefaction and Chao2 already exploit
incidence frequencies \cite{colwell}. Ayed et al.\ study this very feature
missing-mass target and supply nonasymptotic inference for the Bernoulli
product experiment \cite{ayed}. Eriksson treats bounded-set observations:
Proposition~13 gives a joint-incidence covariance for the Good--Toulmin
error on a realized future count, and the paper uses private-block replication
to scale loss \cite{eriksson}. In fact, with $a,b,z,v$ as in
Theorem~\ref{thm:risk} and Poisson future effort $rt$, subtracting the
conditional future sampling noise leaves a centered single-label error
$(-r)^{X_i}-e^{-ra}\ind_{X_i=0}$ for the conditional future mean.
Its pair covariance by the bivariate PGF is
\[
 e^{-v-r(a+b)}\big[e^{(2r+r^2)z}-2e^{rz}+1\big].
\]
Dividing by $r^2$ and letting $r\downarrow0$ recovers $(z+z^2)e^{-v}$.
This identifies the pair kernel as a short-horizon consequence of the same
covariance calculus. Theorems~\ref{thm:risk}--\ref{thm:fixed}
concern the conditional one-batch mean, an indexed-history unbiased risk
statistic, a fixed-type extremal inequality and a uniform fixed-size
remainder. They do not require a normal approximation. The
Finner, holdout and rank procedures target different random quantities.
Their finite-sample proofs use the specified sampling symmetry and the
observed incidence information; selecting scores on the evaluation record
can invalidate calibration. The motivating clock work of Adam Guetz
\cite{guetz} conditions on auxiliary arrivals. The bridges themselves use
classical Poisson conditioning \cite{last}.

Unresolved problems include sharp finite-$n$ risk under a feature budget,
the minimax constant over all estimators, efficient two-sided hit bounds
under partial incidence data, and calibrated inference with uncertain label
matches or nonexchangeable survey effort. The repository audit provides
the exact checks, comparisons with compression and occupancy models, and a
survey-data assessment. No assumption about a conjectural bounded-batch
normal approximation enters the results.

\end{document}